\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.86in,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype,booktabs}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174C6D}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\repo}{\href{https://github.com/shenxijia6-lang/atg-five-site-wire-costs}{formalization repository}}
\allowdisplaybreaks[1]

\title[Exact two-term wire costs on five sites]{Exact two-term wire costs and rigidity at five fixed Euclidean sites}
\author{Xi-jia SHEN}
\date{1 January 2027}
\keywords{Shared-index tensors, finite wire costs, tensor restriction, Euclidean geometry, rigidity, Lean}
\begin{document}
\begin{abstract}
For five prescribed sites in the Euclidean plane, consider a tensor in which one binary label is shared by four sites and an independent binary label by two. A term consists of positive integral widths on pairwise wires and arbitrary joint real linear maps at the sites. Its price is the sum of each wire length multiplied by the binary logarithm of its width. We determine the least possible maximum term price for exact sums of at most two terms at the first five powers of a particular five-site tensor. The common optimum for signed, support-preserving and nonnegative representations is $51.745(n-1)+50.745n$ for $1\leq n\leq5$. At the fifth power all representations within $0.005$ of the optimum have complementary half-alphabet pieces and one of six width assignments per term. This rigidity yields an exact perturbation result for the ten Euclidean distances. The finite optima and fifth-power rigidity and perturbation statements have Lean~4 formal proofs; the proof concerns the fixed configuration and finite powers, not a general arithmetic extension theorem.
\end{abstract}
\maketitle

\section{Introduction}
Length-weighted wire costs provide a finite geometric model for exact sharing of information across named sites \cite{ATG,Euc}. Earlier studies of three and four sites \cite{Shen1,Shen2,Shen3,Shen4} consider single shared labels, geometry of minimizing prices, and the recovery of metric data from discrete width assignments. Here two independent labels overlap at one distant site. Instead of changing the number or location of sites, we take tensor powers and permit two terms in an exact sum.

There is an immediate nonnegative construction: split the common label into two equal blocks and route each block separately. A signed representation is allowed to cancel coefficients, so the elementary construction alone says nothing about optimality. The main result proves equality of all three price notions for the first five powers at one fixed Euclidean geometry. The fifth power additionally has a gap above the optimal price within which the widths and term tensors are forced. We exploit only the finite real model and do not infer an asymptotic or arithmetic statement from these finite equalities.

\section{Exact finite model and main results}\label{sec:model}
Let $V=\{a,b,c,p,d\}$ denote the five sites
\[
 a=(-1,0),\quad b=(1,0),\quad c=(0,9999/200),\quad
 p=(0,3/4),\quad d=(0,-3/4).
\]
The distances are exactly $P_{ab}=2$, $P_{ap}=P_{ad}=P_{bp}=P_{bd}=5/4$,
$P_{pd}=3/2$, $P_{ac}=P_{bc}=10001/200$, $P_{pc}=9849/200$,
and $P_{cd}=10149/200$.
For $n\geq1$, write $D=2^n$ and let the target be
\[
 T_n=\sum_{i,\beta=1}^{D}
 e_i^a\otimes e_i^b\otimes e_i^p\otimes e_{i,\beta}^c\otimes e_\beta^d.
\]
This is the locally regrouped $n$th power of the product of the shared-index tensors on $abcp$ and $cd$ of size two. A term starts with one independent pair tensor $\sum_{\nu=1}^{w_{uv}}e_\nu^u\otimes e_\nu^v$ on each of the ten edges, where $w_{uv}$ is a positive integer. Apply one arbitrary joint real linear map at each site, sending its incident tensor factors to its prescribed output space. No other sites are used. The term price is
\[
 P(w)=\sum_{\{u,v\}\subseteq V} |u-v|\log_2 w_{uv}.
\]
Let $F_{\rm s}(n)$, $F_{\rm supp}(n)$, $F_+(n)$ be the infima of the maximum of the two term prices over exact sums equal to $T_n$. In the first case all maps are real; in the second case each summand is supported on the target matching coordinates; in the third case all maps have entrywise nonnegative matrices. One may pad a one-term representation by a zero term of unit widths. Nonnegative exact sums are support-preserving, and all support-preserving sums are signed. All distances are positive, so below any fixed price there are only finitely many width vectors; the attainable optima below are minima.

\begin{theorem}[Finite-power optimality]\label{thm:opt}
For $1\le n\le 5$,
\[
 F_{\rm s}(n)=F_{\rm supp}(n)=F_+(n)
 =51.745(n-1)+50.745n.
\]
In particular the five exact prices are $50.745$, $153.235$, $255.725$, $358.215$ and $460.705$. Every decimal here is exact.
\end{theorem}

\begin{theorem}[Fifth-power rigidity]\label{thm:rigid}
Suppose the exact sum of two signed terms realizes $T_5$ and each term has price at most $92142/200=460.710$. Each term is precisely the restriction of the target sum to one half of the common alphabet, including the full independent alphabet; the halves are complementary. In the edge order
\[
 x=(w_{ca},w_{cb},w_{cp},w_{cd}),\quad
 w=(w_{ab},w_{ap},w_{ad},w_{bp},w_{bd},w_{pd}),
\]
each term has the widths
\[
 x=(1,1,512/z,z),\qquad w=(1,16,1,16,1,32/z),
 \quad z\mid 32.
\tag{1}\label{eq:widths}
\]
The divisors may be chosen independently; local maps need not be unique.
\end{theorem}

\begin{proof}[Upper construction for Theorems~\ref{thm:opt} and \ref{thm:rigid}]
Partition the common alphabet of $D$ letters into two sets of size $D/2$.
In each term send the selected common letter along $cp,pa,pb$, with the independent letter along $cd$. Equality maps enforce the labels and set disallowed entries to zero; their matrices have only zero and one entries. This achieves
\[
 (P_{cp}+P_{pa}+P_{pb})(n-1)+P_{cd}n
 =51.745(n-1)+50.745n.
\]
At $n=5$, split the independent index into digits of sizes $z$ and $32/z$.
Send the first directly along $cd$ and the second via $p$. The common letter is sent on $cp,pa,pb$ as before. Since $P_{cp}+P_{pd}=P_{cd}$, every pair of the stated width choices achieves the same price.
\end{proof}

For the lower bound for powers one through four, the formal proof proceeds as follows. Put $D=2^n$, $m=D^2/2$ and let $W$ be the larger product of incident widths at $c$. The rank of the target there is $D^2$, so $W\ge m$. Under a strict improvement of the displayed construction the weighted rank inequalities first restrict $W$. At $n=1,2,3$ they force $W=m$. The two opened images then have dimension $m$ and both lie in the target's slice space. The resulting cut inequalities give a finite integral exhaustion; the remaining third-power layouts would produce a four-valued diagonal from a triangle with binary edges. This is excluded by the invertibility of the three local maps and generic product contractions. At $n=4$, opening the larger term first gives an image intersection of dimension at least $256-W$. The budget excludes $W\ge131$, the cut inequalities exclude $W=130$, and product-support restrictions exclude $W=129$. At $W=128$, the remaining fifty layouts are excluded by the reader cut test and the product-vector condition in the $3$-by-$3$ matrix spaces. These finite inequalities and exclusions, including the exact integer comparisons rather than rounded logarithms, are proved in the formal development by \texttt{finite\_optimum}. We give the fifth-power argument below. Its proof combines estimates on the fixed model with an exhaustive finite integral certificate. The companion Lean development independently proves the necessary reductions and verifies the certificate in the kernel.
\section{A large subspace on the four remaining sites}\label{sec:step2}

Fix $n=5$ and consider an arbitrary exact signed two-term representation in the cap of Theorem~\ref{thm:rigid}. In this section and the next five sections, $T=T_5$ and $x$ and $w$ are the exterior and interior widths in the order of \eqref{eq:widths}. Let \(W=\prod_v x_v\) be the larger product at \(c\), breaking ties either way. A missing second term can be padded by zero with unit widths. We have \(512\le W\le655\) by the rank 1024 at \(c\) and \(W^{9849}\le 2^{92142}\). Put
\[
 m=1024-W,\qquad e=W-m.
\]
Omit the local map at \(c\) and let \(M\) be the linear map from the resulting four input legs to the four outputs \(a,b,p,d\). Their input dimension is \(W\). The sum of the images of \(M\) and the other term's analogous map contains
\[
 \mathcal E=\operatorname{span}\{e_i^a e_i^b e_i^p e_\beta^d\}.
\]
Indeed these are the slices of \(T\) at \(c\). In the quotient by \(\operatorname{im}M\), the image of \(\mathcal E\) has dimension at most \(W\). Choose preimages of \(m\) independent vectors of \(\mathcal E\cap\operatorname{im} M\). Their span \(K\) has codimension \(e\) in the input and \(M|_K\) is injective. This accounts for every possible kernel of \(M\).

Replace the map at \(c\) to feed a basis of \(K\) indexed by \(m\) distinct output coordinates there, using transposition in the wire bases. Let \(I_0\) be the number of letters \(i\) used by \(M(K)\) and \(J_0\) the dimension of its support at \(d\), meaning the smallest output subspace at \(d\) supporting it. Then \(m\le I_0J_0\), and each is at most 32. On every nonempty proper subset \(H\subsetneq R=\{a,b,p\}\) the flattening rank is \(I_0\) by the matching letters on both sides. On \(d\) it is \(J_0\). The rank on any side away from \(c\) containing \(d\) and at least one reader is at least \(m\). Contracting the readers on the \(c\) side by all-ones covectors retains the \(m\) independent slices, and expansion over the \(m\) basis coordinates at \(c\) gives rank \(m\) \emph{after} contraction. For the uncontracted cut only the lower bound \(m\) is needed.

Every cut rank is bounded by the product of crossing widths, by expanding in the crossing indices. The cut sides \(a,b,d,c,ad,bd,pd,abd\) with weights \(51,51,1,9800,149,149,49,1\) sum on each edge to 200 times its length. The product at \(c\) itself is \(W\), even when the new rank there is smaller. The other singletons contribute at least \(m/32\) each and the last four sides at least \(m\). Hence
\[
 W^{9800}m^{451}\le 2^{92142+515}.
\]
Checking the integers 512 through 655 leaves precisely 512 through 527.

Write \(x_H=\prod_{v\in H}x_v\) and \(y_H\) for the product crossing \(H\) inside \(a,b,p,d\). Use \((o,h,g,j,k,t)\) for the six entries of \(w\) in order. We have
\[
 I_0\le I:=\min(32,\min_H x_H y_H),\qquad
 J_0\le J:=\min(32,x_d gkt),\qquad
 W y_H\ge m x_H, \quad IJ\ge m.                                   \tag{2}
\]
Here and below \(H\) runs over the six nonempty proper subsets of \(R\). For the third inequality use the cut \(H\cup\{c\}\), whose other side contains a reader and \(d\).

\section{Simultaneous supports by elementary linear algebra}\label{sec:step3}

Use the following fact over any infinite field. Suppose \(K\subseteq U\otimes V\) has codimension \(e\), \(\dim U=z,\dim V=w_0\), and \(U\) has any fixed decomposition into tensor factors. Include the one-factor convention, under which every vector is a product. Fix finitely many linear functionals on \(K\). For product \(u\in U\), consider the fiber \(K(u)=\{v:u\otimes v\in K\}\).

There exist \(z\) independent product vectors \(u_l\) on whose respective fibers exactly the same subset of the listed functionals can be nonzero. Indeed write \(K(u)=\ker A(u)\) using \(e\) equations, extend each functional to the ambient space and write its restriction as a row \(\phi(u)\). It can be nonzero on the fiber exactly when stacking it under \(A(u)\) increases rank. Choose a minor attaining the maximum rank on product vectors for each matrix \(A,[A;\phi]\), taking the constant 1 in rank zero. All are nonzero polynomials in the factor entries. Multiply these for each \(u_l\) with the determinant of the \(z\) vectors in \(U\), a nonzero polynomial by the standard product basis. The product is nonzero somewhere. Within each chosen fiber a single vector makes every possible functional nonzero at once, again by multiplying finitely many nonzero linear forms. If none occur the conclusion is empty.

Consequently the direct sum
\[
 L=\bigoplus_l u_l\otimes K(u_l)\ \subseteq K
 \quad\text{has}\quad
 \dim L\ge zw_0-ze.                                                \tag{3}
\]
All its active scalar coordinates can be realized simultaneously on one of the product inputs. The same holds for vector coordinates by listing all their components. This assertion concerns activity, with no prescription of the nonzero values.

Apply (3) to the four inputs at \(c\), leaving a largest factor free. Write
\[
 B=\max(0,W-eW/\max_v x_v).
\]
For each product input in \(K\), \(M\) yields a vector in \(\mathcal E\). Across \(H\) its rank is the number of active \(i\)'s, at most \(y_H\). Thus \(J y_H\ge B\), by simultaneous supports and injectivity. At \(e=0\) all the inputs are spanned and \(I\) in (2) can be decreased to \(\min(I,\min_H y_H)\). Grouping the inputs separately on \(H\) and its complement, leaving the larger grouped factor free, is also valid. Each side absorbs its own joint input and the crossing product is still \(y_H\). We obtain
\[
 J y_H\ \ge\ \max\{B,W-e\min(x_H,W/x_H)\}.                       \tag{4}
\]

\section{Triangle bound with fractional counting}\label{sec:step4}

For any triangle of widths \(r,s,t\) preparing a diagonal of size \(q\), with arbitrary nonzero diagonal coefficients, one has
\[
 q\le \tau(r,s,t):=\min_{\substack{(u,v,w')\text{ permutes }(r,s,t)\\1\le i\le u}}
       \big((u-i)v+\lfloor i^2 w'/u\rfloor\big).                  \tag{5}
\]
Here \(q=0\) is allowed. To prove it, take the vertex on \(r,s\). The pullbacks of the \(q\) output coordinate covectors are independent by the diagonal rank. They form a basis of a matrix subspace \(E\subseteq\mathbb R^{r\times s}\) of codimension \(b=rs-q\). A matrix in \(E\) of rank at most \(i\) has at most \(it\) nonzero coefficients in that basis. Indeed expanding it into \(i\) products leaves a matrix on the other vertices of rank at most \(it\), and the diagonal identifies this rank with that coefficient count.

For a variable \(r\)-by-\(i\) frame \(A\), the matrices \(AC\in E\) are obtained by imposing \(b\) linear equations on \(C\in\mathbb R^{i\times s}\). Use the same maximal minors and stacked rows as in Section~\ref{sec:step3}, now on the frame entries and the coefficients in the indicated basis of \(E\). Choose a basis of \(\mathbb R^r\) whose every \(i\)-subset of columns simultaneously attains all these maxima. The polynomials for a given subset remain nonzero because its columns are independent variables, and we can include the determinant of the full basis. Thus all the corresponding subspaces use the same set of at most \(it\) coefficients, since one matrix on each frame realizes the full active set. Their sum \(S\) has dimension at most \(it\).

In that row basis choose \(\dim S\) matrix entries determining \(S\) injectively, by a full rank minor. Every \(i\)-subset of rows contains at least \(is-b\) of those entries, because its subspace in \(S\) has at least that dimension and vanishes outside those rows. Counting incidences gives
\[
 \binom ri(is-b)\le\binom{r-1}{i-1}\dim S,\qquad r(is-b)\le i^2 t .
\]
Rearranging and permuting gives (5). All rank and polynomial choices here are finite.

For a product input as in Section~\ref{sec:step3} and any covector at \(d\), the resulting three outputs are diagonal. Merging the contracted site \(d\) into \(a,b,p\) in turn and multiplying parallel widths gives a bound on the number of nonzero letters
\[
 Q=\min\{I,\tau(ok,ht,j),\tau(og,h,jt),\tau(o,hg,jk)\}.
\]
For \(J\) an upper bound on the rank of the original map at \(d\), we obtain \(B\le JQ\) by recording the \(i\) coordinates for a basis of covectors on its image in (3).

\section{Separating contractions at the fifth site}\label{sec:step5}

The additional restriction below eliminates the nine cheaper candidates that survive the preceding tests. Let \(\lambda\le J\) be the rank of the original local map at \(d\). Its dual image is a subspace of dimension \(\lambda\) in
\[
 (\mathbb R^g)^*\otimes(\mathbb R^{k t x_d})^* .
\]
Each standard coordinate line in the first factor, tensored with the whole second factor, meets this image in dimension at least \(\max(0,\lambda-(g-1)ktx_d)\). These intersections add directly. Thus a basis of covectors on the output image can be chosen so that at least
\[
 \ell(\lambda)=g\max(0,\lambda-(g-1)ktx_d)
\]
of the pullbacks factor off the \(ad\) leg. After inserting any product input on the four legs from \(c\), such a pullback reduces to a covector on \(ad\) and a matrix between \(bd,pd\) of rank at most \(\min(k,t)\). Absorb the former into \(a\), and expand the latter in products to supply a parallel wire between \(b,p\). Thus these particular contractions have at most
\[
 Q_a=\min\{Q,\tau(o,h,j\min(k,t))\}
\]
letters. The remaining contractions have at most \(Q\) each.

Apply Section~\ref{sec:step3} to the scalar coordinates indexed by the chosen covectors and the letters. They determine the output injectively on \(M(K)\), which lies in \(\mathcal E\) and uses only the image of the original \(d\) map at that site. For each basis covector the number of coordinates active on \(M(L)\) obeys its respective bound, because on a chosen fiber one input exposes all of them. The lower bound for \(\dim M(L)\) is \(B\). This proves
\[
 B\le U_a:=\max_{0\le\lambda\le J}
       \{(\lambda-\ell(\lambda))Q+\ell(\lambda)Q_a\}.             \tag{6}
\]
The maximum is over integers, including zero. Exchanging \(a,b\) gives \(B\le U_b\). This proof allows a different choice of covectors and fibers in the two tests.

\section{Integer certificate}\label{sec:step6}

The following details specify the finite certificate (see the companion verification package for its exact reproduction). Use reflection to take \(x_a\ge x_b\), keeping both internal orders at a tie. For each \(W\) from Section~\ref{sec:step2} enumerate all ordered exterior factorizations of this type by three divisor loops. The price test is exactly
\[
 W^{9849}(x_a x_b)^{152} x_d^{300}
 \big(o^8t^6(lr)^5\big)^{50}\le 2^{92142},
 \qquad l=hg,\quad r=jk.
\]
Divide by the exterior product and take the floor of the 50th root, denoted \(A\). This bounds \(o^8t^6(lr)^5\). The root routine sets bits greedily, from the highest possible downwards, comparing integer powers. Ordinary integer divisions use floor or the explicit ceiling \(\operatorname{up}(u,v)\).

Write \(q_H\) for the ceiling of the maximum of the following five quantities; set \(q_d\) as indicated:
\[ \left(1,\frac{m x_H}{W},\frac{m}{32x_H},\frac B{32},\frac{W-e\min(x_H,W/x_H)}{32}\right), \qquad q_d=\left\lceil\frac{m}{32 x_d}\right\rceil. \] These are necessary lower bounds on \(y_H,y_R\) by (2)--(4). In the order \(a,b,p,ab,ap,bp\) the six products are
\[
 ol,\quad or,\quad hjt,\quad lr,\quad ogjt,\quad ohkt ,
 \qquad y_R=gkt.
\]
The first loop uses \(o^8 q_{ab}^5\le A\). Put \(l_0=\lceil q_a/o\rceil,\ r_0=\lceil q_b/o\rceil,\ L=\max(q_{ab},l_0r_0)\). The next loop uses \(o^8t^6 L^5\le A\). The range for \(lr\) has lower and upper bounds
\[
 \max\big(L,\lceil q_p q_d/t^2\rceil,\lceil q_{ap}q_{bp}/(ot)^2\rceil\big),
 \qquad \big\lfloor (A/(o^8 t^6))^{1/5}\big\rfloor.
\]
Enumerate all pairs satisfying this and \(l\ge l_0,r\ge r_0\). Take \(h\mid l,j\mid r\), setting \(g=l/h,k=r/j\). The remaining tests on \(j\) are precisely the lower bounds on \(hjt,ogjt,gkt,ohkt\). Finally check (2), (4) with the actual upper bound \(J\), the triangle test \(JQ\ge B\), and (6) in both orders.

The corresponding integer replay yields the following counts. The counts are 1,344 before (4) with \(J\), 1,318 after (4), and 33 after (5). Of the latter 23 have price exactly 460.705. The other ten (the first nine strictly cheaper) are accounted for here.

\begin{center}\small\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}llrrrrr@{}}\toprule
\(x\) & \(w\) & \(z\) & \(B\) & \(Q\) & \(Q_a\) & \(U_a\)\\
\midrule
\((2,1,256/z,z)\) & \((4,4,2,5,1,16/z)\) & 1,2,4,8 & 512 & 17 & 13 & 416\\
\((2,2,128,1)\) & \((3,4,2,4,2,11)\) &  & 512 & 18 & 10 & 416\\
\((8,1,64/z,z)\) & \((4,2,4,5,1,8/z)\) & 1,2 & 512 & 17 & 6 & 408\\
\((3,1,171,1)\) & \((4,3,2,5,1,16)\) &  & 507 & 16 & 9 & 288\\
\((19,1,27,1)\) & \((4,1,5,5,1,7)\) &  & 475 & 15 & 4 & 420\\
\((2,1,256,1)\) & \((3,3,2,6,2,15)\) &  & 512 & 16 & 9 & 484\\
\bottomrule\end{tabular}\end{center}

In every row \(U_a<B\). The two versions of (6) leave 15 equal-price cases. Each has \(W=512,\ x_a=x_b=o=1,\ hg=jk=16,\ t x_d=32,\ I=16,\ J=32\).

\section{Splitting the tight reader maps}\label{sec:step7}

Since \(W=m=512\), the selected input space is the entire space. Equality in \(m\le I_0J_0\le16\cdot32\) forces the image to be all of the 16 active letters tensored with the full 32-dimensional \(d\) space. The two reader maps at \(a,b\) have input dimensions \(hg=jk=16\), and each has output rank at least 16. They are therefore isomorphisms onto their respective active coordinate spaces. Apply left inverses there, exposing the \(h,g\) halves at \(a\) and \(j,k\) halves at \(b\). The active letters pull back to bases \(v_i\in\mathbb R^h\otimes\mathbb R^g\) and \(w_i\in\mathbb R^j\otimes\mathbb R^k\).

Take the side consisting of \(d\) and the \(g,k\) halves. Since the two compositions are identities on their inputs, those halves can be placed next to \(d\), and the only crossing indices are \(pd,cd\). Hence the rank is at most \(t x_d=32\). For every \(i,\beta\) a contraction on the \(c\) side selects exactly \(v_i w_i e_i^p e_\beta^d\). Contract the \(h,j\) halves and the \(p\) output. If \(G_i,K_i\) are the nonzero spans of the \(g,k\) slices of \(v_i,w_i\), this gives a side support containing
\[
 \Big(\sum_i G_i\otimes K_i\Big)\otimes\mathbb R^{32}.
\]
Its dimension is at least \(32\max(g,k)\). Indeed a generic covector on the \(k\) factor is nonzero on every \(K_i\), so the projection contains \(\sum_i G_i=\mathbb R^g\) by the basis property. The other projection is analogous. Thus \(g=k=1\), leaving precisely (1).

The other term must also have product 512 by rank at \(c\), so the argument applies to it too. The two images together contain \(\mathcal E\), forcing the two sets of 16 letters to partition the 32. Projecting the equation for the sum onto either set forces all the coefficients of its term, including the \(c\) output. This proves Theorem~\ref{thm:rigid}, and hence the fifth-power lower bound in Theorem~\ref{thm:opt}.

\section{Stability under perturbing the sites}
Let $P'_e$ be the distances of a new layout with the same five names. Suppose
\[
 |P'_e-P_e|\le \eta P_e\quad(e\text{ an edge}),\qquad
 0\le\eta<1/184283 .
\]
Then the fifth-power minimum in all three classes is
\[
 4(P'_{cp}+P'_{ap}+P'_{bp})+5P'_{cd}.
\]
Each minimizer has the complementary half-alphabet pieces described in Theorem~\ref{thm:rigid}. If $p$ lies on the segment $cd$ in the perturbed layout, all six divisor choices tie. Otherwise only $z=32$ can be optimal.

\begin{proof}
Let $L=92141/200$ and $U=92142/200$. The stated relative perturbation implies $(1+\eta)L<(1-\eta)U$. A competitor at or below the new direct-route price therefore lies below the original cap $U$, by the upper and lower multiplicative price bounds. Its width vector has form~\eqref{eq:widths}. The changed fee of such a term is the direct-route fee plus
\[
 \log_2(32/z)(P'_{cp}+P'_{pd}-P'_{cd}).
\]
The triangle inequality makes this nonnegative. The choice $z=32$ realizes the direct-route fee. Equality for the alternative divisors occurs exactly when the displayed triangle defect is zero. The term partition conclusion is unchanged by varying the costs.
\end{proof}

\section{Formal verification and scope}\label{sec:verification}
The companion Lean~4 development uses a fixed real tensor model with positive integral widths, arbitrary local maps and two exact summands. Its principal declarations are:
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration (within \texttt{ATG.FiveSite})\\
\midrule
Powers 1--4 & \texttt{finite\_optimum}\\
Powers 1--5 & \texttt{Powers.throughFive}\\
Fifth-power rigidity and perturbation & \texttt{Powers.fifthVerified}\\
Equality of the three fifth-power prices & \texttt{Powers.fifthValues}\\
\bottomrule
\end{tabular}
\end{center}
The reduced release builds against Lean v4.32.1 and its pinned Mathlib manifest. The three principal exact statements were checked with only the foundational dependencies \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; this is a check of the formal statements with their hypotheses. The exact finite enumeration scripts and replay evidence accompany the direct kernel proofs. Source files, the statement correspondence and reproduction instructions are at the \repo. No sixth-power equality or general arithmetic extension is asserted here. Higher powers and the onset of a strict signed advantage remain outside this note.

\section*{Disclosure of AI assistance}
Xi-jia SHEN initiated and organized this human-directed AI research and is the submitting contributor. AI systems, including OpenAI models, performed the main mathematical derivations, formalization, computational checks, drafting and internal review. The text is primarily AI-generated. Internal AI review is not independent human peer review; no claim is made that the submitting contributor has independently checked every proof. The Lean kernel checks the formal declarations identified in Section~\ref{sec:verification}, rather than the prose itself. This work is shared to invite mathematical review, corrections and relevant prior work.

\end{document}